\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,left=1.02in,right=1.02in,top=1.0in,bottom=1.0in,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr,enumitem,titlesec}
\definecolor{ink}{HTML}{16334A}
\definecolor{sea}{HTML}{096858}
\usepackage[colorlinks,linkcolor=sea,urlcolor=sea,citecolor=sea,bookmarksnumbered=true,pdftitle={Pairwise FCC crystallization for localized radial interactions},pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\usepackage{tikz}

\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{0.6em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{0.5em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 2pt}{6pt plus 1pt}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt minus 1pt}{4pt plus 1pt}

\newtheoremstyle{fccplain}{7pt}{7pt}{\itshape}{0pt}{\bfseries\color{ink}}{.}{0.5em}{}
\newtheoremstyle{fccdef}{7pt}{7pt}{\normalfont}{0pt}{\bfseries\color{ink}}{.}{0.5em}{}
\theoremstyle{fccplain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\theoremstyle{fccdef}

\newcommand{\head}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\step}[1]{\hyperlink{#1}{#1}}
\newcommand{\st}[2]{\par\medskip\noindent\hypertarget{#1}{}{\color{sea}\small\sffamily\bfseries #1}\enspace\textbf{#2.}\enspace}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\dist}{\operatorname{dist}}\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\dd}{\,\mathrm d}\newcommand{\eps}{\varepsilon}
\newcommand{\vol}{\operatorname{vol}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Pairwise FCC Crystallization for\\[3pt]Localized Radial Interactions\par}
\vspace{8pt}
{\normalsize Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[2pt]
{\small \href{mailto:mohan@atemporalmath.org}{\texttt{mohan@atemporalmath.org}}}\\[4pt]
{\footnotesize 28 December 2026}
\end{center}

\vspace{4pt}
\begin{abstract}\noindent
We prove a crystallization theorem for finite sets in $\R^3$ with a radial pair interaction and no imposed density. A narrow well favours twelve contacts. An energy gap between the shells at $\sqrt{8/3}$ and $\sqrt3$ selects face-centred cubic (FCC) stacking. For fixed well constant $\kappa>0$ and sufficiently small width $\alpha>0$, the infimum of the excess above FCC bulk energy is bounded above and below by positive multiples of $N^{2/3}$, uniformly over the potential class. The only periodic configurations attaining the bulk energy per particle are isometric images of FCC. The hypotheses force $\alpha<5.6\cdot10^{-8}$ and admit smooth potentials with a bounded repulsive core and an attractive tail $-d\alpha r^{-8}$ for $r\ge3$. We also represent the first variation of a bond of length $r>1$ by unit-edge variations in a tube of radius $\sqrt2$. The coefficients are uniformly bounded and their absolute sum lies between $r$ and $Cr$. Both theorems are verified in Lean~4.
\end{abstract}

\head{Why the long bonds matter}
Even when every contact is close to its rest length, small rotations along a long path can accumulate. A second difficulty occurs near a free boundary, where incomplete shells leave uncancelled stresses. An interaction of infinite range requires control of both effects at every length scale.

We use geometric rigidity on balls~\cite{FJM} to choose one rotation at each scale and control nonlinear length errors by the local sum of squared contact strains. For the linear term we work on the reference lattice. Integrating along a segment gives a representation on nearby unit edges, with bounded individual weights and total absolute weight of order $r$. Dilation shows that this order is optimal. A quadratic weight bound would already give a convergent tail estimate in this application. The linear bound is a result about the geometry of individual bonds in its own right.

\head{Results and proof structure}
Theorem~\ref{thm:main} concerns arbitrary finite configurations and periodic sets with any full-rank period lattice. For separated finite sets the key estimate \step{P37} charges missing contacts, interior hexagonal close-packed (HCP) environments and squared contact strains. Pruning in \step{P07} removes the separation requirement from the final energy bound. Lattice boxes give the matching upper bound in \step{P39}.

Theorem~\ref{thm:recon} is independent of the interaction. It gives the representation on the FCC reference lattice, equivariant under its point group. Along a cubic axis the minimum absolute mass is $3r$. Among representations attaining this mass, the smallest possible peak coefficient magnitude is $\sqrt2/4$ (Proposition~\ref{prop:axial}).

\head{Formal proof}The 645-module Lean companion proves the two theorems, the axial proposition and the quantitative estimate \step{P37}. Its inputs include adaptations of work by Wrzos, Conti, Armstrong and Kempe, Goel and the four-neighbour project. Section~\ref{sec:lean} gives credits, the precise verification scope and the differences between the written and formal arguments.

\section{Interactions and the crystallization theorem}\label{sec:main}

\st{P01}{Normalization and admissible potentials}
Let $L=2^{-1/2}\{z\in\Z^3:\sum_i z_i\in2\Z\}$ denote the FCC lattice scaled to nearest-neighbour distance~$1$, and set $s=\sqrt{8/3}$ and $q=\sqrt{7/2}$. For a finite set $X\subset\R^3$ put
\[
 E(X)=\sum_{\{x,y\}\subset X,\ x\ne y}V(|x-y|),\qquad
 e_*=\tfrac12\sum_{v\in L\setminus\{0\}}V(|v|),
\]
where the finite sum runs over unordered pairs. Fix $\kappa>0$. For $0<\alpha<1/10$, take $V\in C^1([0,\infty))$ with $V'$ locally absolutely continuous on $[1+\alpha,\infty)$. Assume $V(1)=-1$, $\lim_{r\to\infty}V(r)=0$, and, writing $p=V'(1)$,
\begin{align*}
 V(r)&\ge \alpha^{-1} &&(0\le r\le1-\alpha),\\
 V(1+t)&\ge-1+pt+\kappa t^2 &&(|t|\le\alpha),\\
 |V''(r)|&\le\alpha^{1/4} &&(\text{a.e.\ on }[1+\alpha,q]),\\
 |V''(r)|&\le\alpha r^{-10} &&(\text{a.e.\ on }[q,\infty)),\\
 \Delta&:= V(s)-3V(\sqrt3)\ge\sqrt\alpha,\qquad
 &\sum_{v\in L\setminus\{0\}}|v|V'(|v|)&=0 .
\end{align*}

\hypertarget{P02}{}
\begin{theorem}[Pairwise FCC crystallization --- {\color{sea}\small\sffamily P02}]\label{thm:main}
For every fixed $\kappa>0$ there exist constants $\alpha_0,c,C>0$ depending only on $\kappa$ such that for every admissible interaction in \step{P01} with $0<\alpha<\alpha_0$ and every integer $N\ge1$,
\[
 cN^{2/3}\ \le\ \inf_{|X|=N} E(X)-Ne_*\ \le\ CN^{2/3}.
\]
The bulk sum converges absolutely and the following conclusions hold.
\begin{enumerate}[label=(\roman*),topsep=3pt,itemsep=2pt,leftmargin=22pt]
\item Closed FCC balls $L\cap\overline{B(0,R)}$ attain the limiting energy per site $e_*$ as $R\to\infty$.
\item Among nonempty simple periodic sets with full-rank period lattices and finite motifs, the energy per site is at least $e_*$, with equality if and only if the crystal is an isometric Euclidean image of $L$.
\end{enumerate}
\end{theorem}

\noindent\textbf{Scope and remarks.} The core quantitative estimate on separated sets is \step{P37}. As shown in Section~\ref{sec:narrow}, the stacking gap and curvature bounds in \step{P01} force the necessary width ceiling $\alpha<5.6\cdot10^{-8}$ (without asserting that every width below that ceiling suffices). Theorem~\ref{thm:main} makes no assertion regarding attainment of finite-$N$ minimizers or uniqueness among arbitrary nonperiodic infinite configurations.

Flatley and Theil~\cite[\S2.1]{FT} proposed removing the triplet term from their model. Here the pair well is modified as explained in \step{P05}. Section~\ref{sec:earlier} compares other pairwise results, including the finite-range model in Sun~\cite{XS}. The example in \step{P06} has a nonzero derivative at every shell beyond radius three.

\section{Uniform bounds and the potential class}\label{sec:bounds}

\st{P03}{Uniform decay and middle-range estimates}
Constants throughout depend only on fixed geometric choices and $\kappa$, uniformly in $\alpha$, $V$, and $N$. Integrability of $V''$ on $[q,\infty)$ yields a finite limit for $V'$ at infinity, which vanishes because $V(r)\to0$. Integrating twice from infinity gives
\[
 |V'(r)|\le \frac{\alpha r^{-9}}{9},\qquad |V(r)|\le\frac{\alpha r^{-8}}{72}\qquad(r\ge q).
\]
Integrating back from $q$ to $1+\alpha$ bounds $|V|+|V'|$ by $C\alpha^{1/4}$ on $[1+\alpha,q]$; in particular $\Delta\le C\alpha^{1/4}$.

\st{P04}{Packing and lattice summability}
Any set separated by at least $9/10$ contains at most $C(1+t)^3$ points in any closed ball of radius $t\ge0$, by packing disjoint balls of radius $9/20$. Summing over dyadic annuli bounds $\sum_{|y-z|\ge T}|y-z|^{-\gamma}$ by $C_\gamma T^{3-\gamma}$ for every $\gamma>3$ and $T\ge1$. On $L$, squared norms are integers and the first three nonzero shells at radii $1,\sqrt2,\sqrt3$ have multiplicities $12,6,24$ by signed coordinate permutations. Consequently $e_*=-6+O(\alpha^{1/4})$, $|p|\le C\alpha^{1/4}$ by lattice stationarity, and $\sum_{v\in L\setminus\{0\}}|v|\,|V(|v|)|$ converges uniformly across admissible potentials.

\st{P05}{Why the well hypothesis is modified}
Set $a=1+\alpha$. In the open-access preprint and institutional postprint of Flatley and Theil~\cite[Definition~2.1, (2.5), (2.7)--(2.8)]{FT}, the pair potential is assumed to satisfy $V\in C^1([0,\infty))$, $V(1)=-1$, $V(\infty)=0$, full convexity $V''\ge1$ throughout $(1-\alpha,a)$, and the outer bounds $|V''|\le\alpha^{1/4}$ on $[a,q]$ and $|V''|\le\alpha r^{-10}$ on $[q,\infty)$. Read pointwise as classical second-derivative bounds, the outer conditions make $V'$ locally Lipschitz on $[a,\infty)$ by the mean value theorem, with $tV'(t)\to0$ as $t\to\infty$. Convexity on $[1,a]$ and $C^1$ matching at $a$ would then force
\[
 -1=V(1)\ \ge\ V(a)-\alpha V'(a)
 \ =\ \int_a^\infty(t-1)V''(t)\dd t,
\]
whose absolute value is at most $\tfrac12\alpha^{1/4}(q-1)^2+\tfrac18\alpha q^{-8}<1$ for all $0<\alpha<1/10$, a contradiction (and bare almost-everywhere derivative bounds on a merely $C^1$ function would not justify integration by parts). Replacing pointwise well convexity by the supporting quadratic at $r=1$ in \step{P01} preserves the exact lower Taylor bound invoked at~\cite[(6.24)--(6.26)]{FT} when $\kappa=1/2$, while allowing $V''$ to turn negative near $1\pm\alpha$ so smooth transitions exist. We also require only first-order stationarity from their dilation condition (recovering global dilation optimality among periodic crystals in \step{P42}) and omit their sign condition $V'(\sqrt3)\ge0$.

\subsection{Smooth examples with an inverse-eighth-power tail}\label{sec:examples}

\st{P06}{Nonemptiness}
Following the bump construction of~\cite[Section~2]{N1}, let $\beta(u)=\exp[-u^2/(1-u^2)]$ for $|u|<1$ and $0$ otherwise. Choose a smooth nonnegative core $A$ equal to $\alpha^{-1}$ on $[0,1-\alpha]$ and vanishing on $[1-\alpha/2,\infty)$, a smooth bump $\eta$ compactly supported in $(\sqrt2,\sqrt3)$ with $\eta(s)=1$, and a tail $T(r)=-c_0\alpha\chi(r)r^{-8}$ for $r>0$, with $T(0)=0$, where $\chi\in C^\infty(\R)$ vanishes on $(-\infty,2]$ and equals $1$ on $[3,\infty)$. Setting $t=r-1$ and
\[
 p=-\frac1{12}\sum_{v\in L,\ |v|>1}|v|T'(|v|),\qquad
 V(r)=A(r)+(-1+pt)\beta(t/\alpha)+\sqrt\alpha\,\eta(r)+T(r),
\]
we have $p=O(\alpha)$, $V'(1)=p$, exact lattice stationarity, and $\Delta=\sqrt\alpha$ because $\operatorname{supp}\eta$ misses all FCC shells. Since $1-\beta(u)\ge u^2$ on $|u|\le1$, the well surplus is at least $(1-pt)t^2/\alpha^2$. Choosing $c_0>0$ small via $\sup_{r\ge q}r^{10}|(\chi r^{-8})''|<\infty$ and then $\alpha$ small relative to $\kappa$ and $\|\eta''\|_\infty$ satisfies every clause of \step{P01}.

\head{Explicit smooth family verified in Lean}
The formal proof (\texttt{Fcc.nonemptyProof}) verifies a concrete $C^\infty(\R)$ family for every $\kappa>0$. Let $S(t)=f(t)/(f(t)+f(1-t))$ be the standard smooth step built from $f(t)=e^{-1/t}$ for $t>0$ and $f(t)=0$ otherwise. Writing $u=(r-1)/\alpha$, define
\begin{align*}
 F(r)&=S(r-2)r^{-8}\quad(F(0)=0),\qquad W(u)=S(2+4u)\,S(2-4u),\\
 \eta_0(r)&=S(20(r-\tfrac32))\,S(20(\tfrac{17}{10}-r)).
\end{align*}
Choose $B_0>0$ bounding both $r^9|F'(r)|$ and $r^{10}|F''(r)|$ for all $r\ge1$, and set
\[
 d=B_0^{-1},\qquad w=\frac{d}{12}\sum_{v\in L\setminus\{0\}}|v|F'(|v|),
\]
which converges by \step{P04}. With $t=r-1$, define
\[
 V(r)=\alpha^{-1}S(-2-4u)+(-1+w\alpha t+\kappa t^2)W(u)
       +\sqrt\alpha\,\eta_0(r)-d\alpha F(r).
\]
Whenever $(|w|+\kappa)\alpha^2\le1$, the quadratic factor $-1+w\alpha t+\kappa t^2$ is nonpositive throughout $|t|\le\alpha$, so multiplying by $W(u)\in[0,1]$ only raises it. Near $r=1$ we have $W(u)\equiv1$ and slope $w\alpha$. Because $[1.5^2,1.7^2]=[2.25,2.89]$ contains no integer while $s^2=8/3\in(2.25,2.89)$, $\eta_0$ vanishes on every FCC shell and equals $1$ throughout $[1.55,1.65]$, which contains $s$. Hence the lattice stress is $12w\alpha-d\alpha\sum_{v\ne0}|v|F'(|v|)=0$, the stacking gap is $\sqrt\alpha$, the middle curvature bound holds once $\alpha^{1/4}\|\eta_0''\|_\infty\le1$, the tail curvature bound holds uniformly by choice of $d$, and $V(r)=-d\alpha r^{-8}$ for all $r\ge3$.

\subsection{Necessary upper bound on the well width}\label{sec:narrow}

Even prior to the coercivity absorption in \step{P37}, the combination of the stacking gap and outer curvature bounds in \step{P01} restricts $\alpha$ numerically. Write $t=\sqrt3$, $m=(3t-s)/2$, and $A=\alpha^{1/4}$, so that
\[
 1+\alpha<s<t<m<q,\qquad (s-t)+2(m-t)=0.
\]
Since $|V'(z)-V'(x)|\le A|z-x|$ on $[1+\alpha,q]$ by absolute continuity, the Taylor remainder $|V(y)-V(x)-V'(x)(y-x)|$ is bounded by $\tfrac12 A(y-x)^2$ on $[1+\alpha,q]$. Expanding at $t$ and at $q$ cancels $V'(t)$ via the midpoint weight $m$:
\begin{align*}
 V(s)-3V(t)+2V(m)&\le \tfrac34 A(t-s)^2,\\
 -2V(m)&\le 2|V(q)|+2(q-m)|V'(q)|+A(q-m)^2.
\end{align*}
Applying \step{P03} at $q$ gives
\[
 \Delta\ \le\ \big[\tfrac34(t-s)^2+(q-m)^2\big]A
 +\left[\frac1{36q^8}+\frac{2(q-m)}{9q^9}\right]\alpha.
\]
Squaring verifies the rational enclosures $1.63299<s<1.63300$, $1.73205<t<1.73206$, and $1.87082<q<1.87083$, whence $q-m<0.089255$, $q^8>149$, $q^9>278$, and the two bracketed coefficients are at most $0.01533$ and $0.0003$. Thus
\[
 A^2=\sqrt\alpha\le\Delta\le 0.01533\,A+0.0003\,\alpha\le 0.01533\,A+0.0003\,A^2,
\]
forcing $A\le0.01534$ and therefore $\alpha\le0.01534^4<5.6\cdot10^{-8}$ (\texttt{Fcc.necessaryWidth}). This necessary condition uses neither core repulsion nor lattice stationarity; we do not compute an explicit lower bound for the sufficient crystallization threshold $\alpha_0(\kappa)$.

\section{Separation and fixed close-packed patches}\label{sec:patches}

\st{P07}{Core pruning}
Compare Nilsson's deletion argument~\cite[\S\S4 and 7]{N1}, which uses maximal cube occupancy. We use maximal short-pair degree and a colouring. Given a nonempty finite configuration $X\subset\R^3$, connect distinct pairs at distance $\le1-\alpha$. While an edge remains, select a vertex of maximum degree $k\ge1$; its $k$ short pairs contribute at least $k/\alpha$. Colour the remaining subgraph greedily with $k+1$ colours so each colour class is $(1-\alpha)$-separated. Within each class, the chosen vertex sees $O(1)$ points within distance $q$, no negative core contributions, well contributions bounded below by $-(1+|p|\alpha)$, bounded middle contributions (\step{P03}), and an $r^{-8}$ tail sum bounded via \step{P04}. Deleting this vertex therefore lowers $E$ by at least $k/\alpha-C(k+1)\ge1/(2\alpha)$ (using $k+1\le2k$ to fix a single smallness threshold in $\alpha$). After $m$ deletions, the nonempty separated remainder $X'$ satisfies
\[
 E(X)-|X|e_*\ \ge\ E(X')-|X'|e_*+\frac{m}{2\alpha}
\]
once $e_*<0$.

\st{P08}{Contact graph}
Assume henceforth that $X$ is separated by $>1-\alpha$, and let $\mathcal E$ denote the set of unordered pairs at distance $\le1+\alpha$. For sufficiently small $\alpha$, every vertex has degree at most $12$: otherwise, translating centres and passing to a subsequential limit as $\alpha\downarrow0$ would produce $13$ points on the unit sphere at mutual distances $\ge1$, contradicting the three-dimensional kissing bound~\cite[Theorem~3.4]{FT},~\cite{Mu}. Put
\[
 D=\{x\in X:\deg x<12\},\ \ M=\sum_{x\in X}(12-\deg x),\ \ 
 d_e=|x-y|-1\ (e=\{x,y\}\in\mathcal E),\ \ Q=\sum_{e\in\mathcal E}d_e^2.
\]
Sites of degree $12$ are called \emph{full}. For every nonempty finite separated $X$, $D\ne\varnothing$ (\step{P38}).

\st{P09}{Local Barlow approximation}
Fix patch radius $12$ and tolerance $\eps>0$ small enough for \step{P10}--\step{P13}. Following Goel's compactness lemma~\cite[Lemma~2.1]{G} with collars tending to infinity and width cutoffs tending to zero (below the \step{P08} threshold $\delta$), every site in the limiting infinite unit-separated packing has exactly $12$ unit contacts. Hales's classification~\cite[Theorem~1, lengths halved]{H} (proved formally via Sections~\ref{sec:hales-gap}--\ref{sec:hales-equator}) restricts every contact star to the FCC or HCP configuration, and Goel's layer completion passes from local stars to a single global Barlow stacking of triangular layers at vertical spacing $\sqrt{2/3}$ with horizontal shifts $\sigma_i(a_1+a_2)/3$ ($\sigma_i\in\Z/3$, $\sigma_i\ne\sigma_{i+1}$, where $a_1,a_2$ are unit vectors at $60^\circ$). Choosing $L_0>16$ above the compactness collar radius ensures that for small $\alpha$, every $x\in X$ with $\dist(x,D)>L_0$ admits a rooted $\eps$-match covering the physical and reference radius-$12$ balls, with extra neighbours up to $\delta$ excluded by \step{P08}. For the global decomposition into parallel hexagonal layers see also B\"or\"oczky and Szab\'o~\cite{BS}.

\st{P10}{Exact contact bijection}
The second distance in any Barlow stacking is $\sqrt2$. Taking $1+\alpha+2\eps<\sqrt2$, at every matched site within radius~$9$ of the patch centre all physical contacts lie inside the radius-$12$ window and must map to ideal unit contacts; since both stars have cardinality $12$, the match restricts to a contact bijection.

\st{P11}{Quantitative $O(\alpha)$ upgrade}
Decompose the reference Barlow stacking into its standard slab tiling of unit regular tetrahedra and octahedra~\cite[Section~2]{G}. Cells whose interiors intersect the open ball $B(0,6)$ form a bounded, face-connected collection (via generic polygonal paths avoiding cell edges) whose closures cover $B(0,5)$ and whose vertices lie inside $B(0,8)$, where \step{P10} holds. Quantitative cell rigidity (\step{P12},~\cite[Lemma~2.2]{G}) upgrades vertex errors across this patch in a single rigid frame from $O(\eps)$ to $C\alpha$.

\section{Cell rigidity and the stacking identity}\label{sec:stacking}

\st{P12}{Local cell rigidity and face propagation}
We use Goel's cell rigidity estimate~\cite[Lemma~2.2]{G}. The six lengths of a regular tetrahedron determine the Gram matrix based at one vertex. It is positive definite, so in a fixed frame small length errors give proportionally small vertex errors. For the octahedron, rescale the vertices to $\pm e_i$ and denote the velocities by $u_i\pm w_i$. Vanishing length variations give
\[
 (\sigma e_i-\tau e_j)\cdot(u_i-u_j+\sigma w_i-\tau w_j)=0
 \qquad (i\ne j,\quad\sigma,\tau=\pm1).
\]
In the coefficients of the individual signs, $u_i$ and $u_j$ agree in coordinates $i$ and $j$. Hence all $u_i$ coincide. The constant terms make all pair sums of the diagonal entries of $(w_1,w_2,w_3)$ zero. The diagonal vanishes, and the mixed terms give skew symmetry. The kernel therefore consists precisely of infinitesimal rigid motions.

To remove these six degrees of freedom, put one vertex of a face at zero, the second on a fixed ray and the third in a fixed half-plane through the ray. All three face lengths remain free. The twelve length differentials on the twelve remaining variables are independent. The inverse function theorem gives linear control near the ideal cell. The initial $\eps$-match fixes the side of each shared face. Agreement at three noncollinear vertices controls the relative rotations and translations of adjacent cells to $O(\alpha)$. The bounded face-connected chains of \step{P11} give a single rigid fit on $B(0,5)$ with error $C\alpha$.

\st{P13}{Site types and exceptional sets}
Fix $L_0$ as above and define $J=\{x\in X:\dist(x,D)\le L_0\}$ and $G=X\setminus J$. Set $H(x)=1$ if $x$ is full and its $12$ contacts determine exactly three unordered pairs at distance $>1.96$ (equivalently, six ordered pairs), and $H(x)=0$ otherwise. An ideal hexagonal star has exactly three antipodal contact pairs (at distance~$2$) while an ideal cubic star has six, and every non-antipodal pair in either star has distance at most $\sqrt{11/3}\approx1.915<1.96$. By \step{P11}, $H$ accurately classifies every $x\in G$ and all of its contacts (including contacts lying in $J$). Put
\[
 h=\sum_{x\in G}H(x),\qquad B=J\cup\{x\in G:H(x)=1\},\qquad
 b=|B|=|J|+h,\qquad |J|\le C_{L_0}|D|\le C_{L_0}M,
\]
and call sites in $X\setminus B$ \emph{pure}.

\st{P14}{Second-range shell counts}
For an ideal Barlow site $x$, let $m(x)\in\{0,1,2\}$ count how many of the two layers at offset $\pm2$ return to the central stacking letter. Enumeration of in-plane norms $i^2+ij+j^2$ (with shifts $0,\pm1/3$) and vertical offsets $0,\sqrt{2/3},2\sqrt{2/3}$ shows that noncontact distances $\le q=\sqrt{7/2}$ split as follows (the next squared distance being $\ge11/3>7/2$):
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
Layer offset & $\sqrt2$ & $s=\sqrt{8/3}$ & $\sqrt3$\\
\midrule
Same layer ($0$) & $0$ & $0$ & $6$\\
Adjacent layers ($\pm1$ combined) & $6$ & $0$ & $12$\\
Offset-two layers ($\pm2$ combined) & $0$ & $m(x)$ & $6-3m(x)$\\
\bottomrule
\end{tabular}
\end{center}
The strict gap above $\sqrt3<q<\sqrt{11/3}$ together with \step{P10}--\step{P11} preserves these exact counts on $G$. Compare the aligned second layers in Sun~\cite[\S3.2, Fig.~3]{XS}. A central HCP site can have no such alignment. The summation in \step{P15} accounts for its neighbours.

\st{P15}{Stacking summation identity}
In layer $i$, $H_i=\mathbf1_{\sigma_{i-1}=\sigma_{i+1}}$ and $m_i=H_{i-1}+H_{i+1}$. Splitting the $12$ unit contacts into $6$ in-plane and $3+3$ adjacent-layer neighbours yields the graph Laplacian identity of~\cite[Section~4.1]{G},
\[
 m(x)=2H(x)+\frac13\sum_{y\sim x}(H(y)-H(x)),
\]
which also shows axis independence. Summing over $G$ cancels internal edges; since at most $12|J|$ contact edges exit $G$, we obtain $|\sum_{x\in G} m(x)-2h|\le4|J|$.

\section{Uniform charts in the pure cubic region}\label{sec:charts}

\st{P16}{Multiscale chart statement}
Let $S=\{v\in L:|v|=1\}$. Whenever $x\in X$, $T\ge10$, and $B(x,100T)\cap X\subset X\setminus B$, there exists a map $\Phi:L\cap B(0,T)\to X$ with $\Phi(0)=x$ that maps interior reference stars bijectively onto physical contact stars and covers $X\cap\overline{B(x,T/4)}$, together with a piecewise-affine interpolant $u$ satisfying
\[
 \big||u(z)-u(z')|-|z-z'|\big|\ \le\ C\alpha|z-z'|
 \qquad(z,z'\in B(0,T)).
\]
Here a reference site is interior if it and all its unit neighbours belong to the chart domain. Compare~\cite[Propositions~3.14 and~4.2]{FT}; \step{P17}--\step{P21} give the transport and distortion proof.

\st{P17}{Frame transport}
At each pure site, \step{P11} furnishes a proper rotation (since $-S=S$) identifying $S$ with its physical contact vectors up to $C\alpha$. Taking its orbit under the $24$-element proper cubic symmetry group of $L$, any two descriptions of the same pure star differ by a unique cubic rotation up to $O(\alpha)$, because preserving distances in $\{1,\sqrt2,\sqrt3,2\}$ within $O(\alpha)$ fixes an orthogonal symmetry of $L$ near $\SO$. Across any contact edge between pure sites, \step{P11} gives a joint cubic patch (in adjacent layers, four consecutive letters without hexagonal stars must cycle monotonically), selecting a unique target frame within $O(\alpha)$ of the source frame while all $23$ alternatives remain separated by a fixed gap. This defines deterministic one-step frame and site transport along $S$.

\st{P18}{Word relations}
Compare~\cite[Sections~4.3--4.4]{Y}. Inside the pure region, two words of length $\le4$ starting at the same framed site with equal lattice displacement terminate within $C\alpha$ in both position and frame; minimum separation and the discrete cubic group gap force exact equality of the terminal framed states. Taking the FCC basis $b_1=(1,1,0)/\sqrt2$, $b_2=(1,0,1)/\sqrt2$, $b_3=(0,1,1)/\sqrt2$ (so $S=\{\pm b_i:1\le i\le3\}\cup\{\pm(b_i-b_j):1\le i<j\le3\}$), every $S$-word of length $\le n=\lceil20T\rceil$ expands to at most $2n$ signed basis steps, stays inside the pure ball $B(x,100T)$ since $2n(1+\alpha)<100T$, and reduces via adjacent commutations and cancellations to a unique sorted basis word. Each local replacement preserves the terminal framed state of its subword. The unchanged suffix therefore starts at exactly the same site with exactly the same frame.

\st{P19}{Simplicial interpolant prior to injectivity}
Because the Gram matrix of $(b_1,b_2,b_3)$ has least eigenvalue $1/2$, every $z\in L\cap B(0,6T+2)$ admits a basis word of length $\le\sqrt6|z|<n-1$, yielding a well-defined lattice lift $\Phi$ preserving all unit-neighbour relations even before global injectivity is established. Following~\cite[Definition~3.10]{FT}, interpolate $\Phi$ affinely on each unit tetrahedron and on the eight simplices obtained by subdividing each unit octahedron at its centroid (assigning the centroid the mean of its six vertex images). Every vertex of a cell is reachable in at most two steps from a base vertex, so transport approximates the cell by one rigid motion to $O(\alpha)$, giving $u\in W^{1,\infty}(B(0,6T);\R^3)$ with $\dist(\nabla u,\SO)\le C\alpha$ almost everywhere.

\section{Distortion, coverage, and chart overlaps}\label{sec:distortion}

\st{P20}{Uniform bilipschitz control}
On every ball $A=B(a,t)\subset B(0,6T)$, scale-invariant $L^2$ geometric rigidity~\cite[Theorem~3.1]{FJM} and the ball Poincar\'e inequality yield a rotation $R_A\in\SO$ such that
\[
 \left(\frac1{|A|}\int_A |u(z)-u_A-R_A(z-a)|^2\dd z\right)^{1/2}
 \le C\alpha t,\qquad u_A=\frac1{|A|}\int_A u.
\]
Since $R_A(z-a)$ averages to zero on concentric balls, comparing half-radius means by Cauchy--Schwarz and summing dyadically gives $|u(a)-u_A|\le C\alpha t$ by continuity. For distinct $a,b\in B(0,T)$ with $t=|a-b|$, applying the display on $B(a,2t)$ to the means over $B(a,t)$ and $B(b,t)$ yields $|u(a)-u(b)-R_{B(a,2t)}(a-b)|\le C\alpha t$, establishing \step{P16} and injectivity.

\st{P21}{Surjectivity onto nearby atoms}
Let $p'\in X\cap\overline{B(x,T/4)}$ and choose a closest chart image $y=\Phi(z)$ with $z\in L\cap B(0,T)$. Then $|y-x|\le T/2$, so \step{P20} places the entire reference star of $z$ inside $B(0,T)$. Every unit vector $n\in\R^3$ satisfies $\max_{s'\in S}n\cdot s'\ge1/\sqrt2$ (as its two largest coordinate magnitudes sum to at least~$1$). If $p'\ne y$, applying the local frame at $y$ to $n=(p'-y)/|p'-y|$ produces a chart neighbour $y'$ with
\[
 |p'-y'|^2-|p'-y|^2\ \le\ (1+\alpha)^2-2(1-\alpha)\big(1/\sqrt2-C\alpha\big)\ <\ 0,
\]
contradicting minimality of $|p'-y|$. Hence $p'=y$, and \step{P08} ensures interior stars exhaust physical contacts.

\st{P22}{Chart transition rigidity}
Whenever two charts contain the full interior star of a common atom, their transition on that star is the restriction of an affine lattice isometry whose linear part is an orthogonal symmetry of $L$ by the distance gap of \step{P17}. Two adjacent interior stars share their two centres plus four noncollinear common neighbours (for the edge from $0$ to $(1,1,0)/\sqrt2$, the four shared neighbours $(1,0,\pm1)/\sqrt2$ and $(0,1,\pm1)/\sqrt2$ span an affine plane off the origin), forcing both stars to induce the exact same affine lattice isometry along any connected chain of shared interior stars.

\st{P23}{Depth-adapted chart selection}
Fix $K=10^4$. Since $D\subset B$ and $D\ne\varnothing$, every $x\in X$ has finite depth $\rho_x=\dist(x,B)$ and chart scale $R_x=\rho_x/K$. Call $x$ \emph{active} (or \emph{deep}) when $R_x\ge2$; at each active $x$ fix one chart $\Phi_x$ with $T=40R_x$ (requiring pure radius $4000R_x<\rho_x$) and retain all ordered reference displacements $v\in L$ with $1<|v|\le R_x$. Unit contacts are accounted for globally. The remaining sites form the collar $\mathcal C=\{x\in X:R_x<2\}$, which satisfies $|\mathcal C|\le C_K b$ by \step{P04} and outside which $m(x)=0$.

\section{Long-pair variation on the FCC lattice}\label{sec:recon}

\st{P24}{Bond integral of the first variation}
For $v\in L$ with $r=|v|>1$, set $n=v/r$. Given any velocity field $w:L\to\R^3$, let $\widetilde w$ denote its \step{P19} piecewise-affine interpolant, and define the first-order length variations $L_vw=n\cdot(w(v)-w(0))$ and $L_aw=(j-i)\cdot(w(j)-w(i))$ for each unoriented unit lattice edge $a=\{i,j\}$. Integrating along the segment $[0,v]$ gives
\[
 L_vw=\int_0^r n^\top\operatorname{sym}\nabla\widetilde w(tn)n\dd t,
 \qquad \operatorname{sym}F=\tfrac12(F+F^\top),
\]
selecting one incident closed simplex on each open subinterval even when $[0,v]$ runs along shared faces or edges (see~\cite[Section~3]{OS} and~\cite[Section~2.3]{Sh}). On a common face the affine restrictions agree. Their derivatives in any direction tangent to the face agree as well, so the integrand does not depend on the chosen incident simplex. The same argument applies on an edge.

\begin{theorem}[Unit-bond reconstruction of long-pair variations]\label{thm:recon}
There exist a constant $C>0$ and, for every $v\in L$ with $r=|v|>1$, a finitely supported real family $(c_{v,a})$ indexed by unoriented unit edges $a$ of $L$ such that
\[
 L_v=\sum_a c_{v,a} L_a,\qquad
 \sum_a |c_{v,a}|\le Cr,\qquad
 \sup_a|c_{v,a}|\le C,
\]
with every endpoint of every supporting edge at distance at most $\sqrt2$ from the segment $[0,v]$ and $c_{Rv,Ra}=c_{v,a}$ for every orthogonal transformation $R$ preserving $L$. Conversely, every finite unit-edge representation of $L_v$ (without support or symmetry restrictions) satisfies $\sum_a c_{v,a}=r$ and hence $\sum_a|c_{v,a}|\ge r$.
\end{theorem}

\st{P25}{Cellwise factorization}
On each simplex, $w\mapsto n^\top\operatorname{sym}\nabla\widetilde w\,n$ is a linear functional of the parent cell's vertex velocities that vanishes on infinitesimal rigid motions because $\widetilde w$ reproduces affine fields. By \step{P12}, infinitesimal rigid motions form the exact kernel of the parent-cell unit-edge variation map $D$. Choosing a fixed linear right inverse $U$ of $D$ on $\operatorname{im}D$ (extended by zero on $(\operatorname{im}D)^\perp$) gives $w-UDw\in\ker D$, so $\ell_n(w)=\ell_n(UDw)$ with edge-$a$ coefficient $\ell_n(Ue_a)$. Continuity in $n\in S^2$ and translation to the finitely many parent cell shapes around~$0$ yield a uniform bound $\sum_a|b_a(n)|\le K_1$.

\subsection{Finite segment partition and symmetry averaging}\label{sec:recon-proof}

\st{P26}{Proof of Theorem~\ref{thm:recon}}
Compare~\cite[Lemma~2.4]{G}. Intersect $[0,v]$ with the finitely many closed simplices of the bounded grid neighbourhood it meets. Each nonempty intersection is a closed parameter interval in $[0,r]$; sorting distinct endpoints partitions $[0,r]$ into subintervals $[t_i,t_{i+1}]$ each wholly contained in at least one visited simplex (checked at its midpoint, requiring no generic perturbation). Choosing one covering simplex with local coefficients $b_{i,a}(n)$, extended by zero to all other unit edges, on $[t_i,t_{i+1}]$ and setting
\[
 \widehat c_{v,a}=\sum_i(t_{i+1}-t_i)b_{i,a}(n)
\]
telescopes the piecewise increments to $L_vw$ with $\sum_a|\widehat c_{v,a}|\le K_1 r$. Every parent-cell vertex lies within the cell diameter $\sqrt2$ of its simplex. Moreover, for any endpoint $z$ of an edge $a$, all active parameters lie in $\{t\in[0,r]:|tn-z|\le\sqrt2\}\subset[|z|-\sqrt2,|z|+\sqrt2]$, whose disjoint open subintervals have total length at most $2\sqrt2$; hence $|\widehat c_{v,a}|\le 2\sqrt2 K_1$. Averaging over the finite orthogonal point group $\mathcal G$ of $L$,
\[
 c_{v,a}=\frac1{|\mathcal G|}\sum_{R\in\mathcal G}\widehat c_{Rv,Ra},
\]
preserves representation, tube support, and both norm bounds while enforcing $\mathcal G$-equivariance. Finally, testing against the dilation field $w(z)=z$ (Maxwell's lemma~\cite{M}) gives $L_aw=1$ and $L_vw=r$, whence $\sum_a c_{v,a}=r\le\sum_a|c_{v,a}|$.\hfill$\square$

\subsection{Local rotation alignment and segment traces}\label{sec:traces}

\st{P27}{Ball alignment controlled by local strain}
For an active root $x$ and a retained vector $v$ of length $r$, let $Q_{x,8r}$ sum $d_e^2$ over physical contacts with both endpoints in $B(x,8r)$. On each parent cell meeting $B(0,4r)$ apply \step{P12} with the actual maximum error of its unit edges. The initial tolerance fixes the proper branch. On a tetrahedron the three differences from a vertex determine the gradient by a fixed inverse matrix. On an octahedral simplex the additional centre error is the mean of the vertex errors. There are only finitely many such matrices up to translation. Thus the integral of $\dist(\nabla u,\SO)^2$ over the cell is bounded by $C$ times the sum of squared edge errors, even if that sum vanishes.

Bounded overlap and chart injectivity imply that any one physical edge is counted only a bounded number of times. All cell vertices map inside $B(x,8r)$ since $(1+C\alpha)(4r+\sqrt2)<8r$. Scale invariance of geometric rigidity~\cite[Theorem~3.1]{FJM} gives one rotation $R\in\SO$ with
\[
 \int_{B(0,4r)}|\nabla u-R|^2\dd z\ \le\ C Q_{x,8r}.
\]

\st{P28}{Simplicial volume-to-segment trace}
Put $W(z)=R^\top u(z)-z$, $\delta_vW=W(v)-W(0)$, and $\delta_aW=W(j)-W(i)$. Every simplex selected along $[0,v]$ in \step{P24} or incident to a supporting edge $a$ lies in $B(0,4r)$ up to boundary faces, has constant gradient, volume bounded uniformly below, and diameter $\le\sqrt2$. For each simplex the parts of the segment assigned to it have total length at most its diameter. Thus the integral of $|\nabla W|^2$ along the segment is bounded by a constant times its volume integral on the ball. Apply Cauchy--Schwarz along the segment. For each unit edge choose an incident simplex and use the same volume comparison. Each simplex is used only a bounded number of times. These estimates give
\[
 |\delta_v W|^2\ \le\ Cr Q_{x,8r},\qquad
 \sum_{a:\,c_{v,a}\ne0}|\delta_aW|^2\ \le\ C Q_{x,8r}.
\]

\section{Nonlinear bond errors and bulk stress}\label{sec:nonlinear}

\st{P29}{Second-order distance remainder}
Using the exact Euclidean identity
\[
 |v+z|-r-n\cdot z=\frac{|z|^2-(|v+z|-r)^2}{2r}\in\left[0,\frac{|z|^2}{2r}\right]
\]
on $R^\top(u(v)-u(0))=v+\delta_vW$ and on each unit supporting edge, Theorem~\ref{thm:recon} cancels the linear parts $n\cdot\delta_vW=\sum_a c_{v,a}(j-i)\cdot\delta_aW$ and bounds $d_{x,v}=|\Phi_x(v)-x|-r$ via \step{P28} without any smallness assumption on $Q_{x,8r}$:
\[
 \left|d_{x,v}-\sum_a c_{v,a}d_{\Phi_x(a)}\right|
 \ \le\ \frac{|\delta_vW|^2}{2r}+\frac{\sup_a|c_{v,a}|}{2}\sum_{a:\,c_{v,a}\ne0}|\delta_aW|^2
 \ \le\ C Q_{x,8r},\qquad
 |d_{x,v}|^2\ \le\ Cr Q_{x,8r}.
\]

\st{P30}{Taylor expansion of retained shells}
By \step{P20}, deformed lengths of reference radius $r$ lie in $I_r=[(1-C\alpha)r,(1+C\alpha)r]$, which falls inside $[1+\alpha,q]$ for $r=\sqrt2,\sqrt3$ and inside $[q,\infty)$ for $r\ge2$ once $\alpha$ is small. Writing $d=d_{x,v}$, absolute continuity of $V'$ and \step{P29} bound
\[
 \left|V(r+d)-V(r)-V'(r)\sum_a c_{v,a}d_{\Phi_x(a)}\right|
 \ \le\ C\Big(|V'(r)|+r\|V''\|_{L^\infty(I_r)}\Big)Q_{x,8r}.
\]
For a fixed displacement $v$, any physical contact $e$ belongs to $Q_{x,8r}$ for at most $Cr^3$ roots $x$ (\step{P04}). Summing over $v$ with the $O(\alpha r^{-9})$ tail decay of $|V'(r)|+r|V''|$ yields total nonlinear remainder at most $C\alpha^{1/4}Q+C\alpha Q\sum_{|v|\ge2}|v|^{-6}\le C'\alpha^{1/4}Q$.

\st{P31}{Ideal bulk stress multiplier}
Let $m_r$ denote the cardinality of the FCC shell of radius $r>1$, and let $A_r(e)$ denote the total reconstruction weight received by an unoriented physical contact $e\in\mathcal E$ from all active roots' retained pairs of \emph{reference} length~$r$. On the infinite ideal lattice, each parallel template edge translates onto a fixed unit edge $e$ uniquely, and signed coordinate permutations act transitively on the six unoriented unit-edge directions of $L$. By equivariance and the dilation identity $\sum_a c_{v,a}=r$ summed over all $m_r$ shell vectors (\step{P26}), every ideal unit edge receives the exact weight $t_r=m_r r/6$.

\section{Boundary accounting and omitted tails}\label{sec:boundary}

\st{P32}{Exact interior weight agreement}
We adapt~\cite[\S4.3]{G}. Let both endpoints of the physical contact $e$ have depth at least $4Kr$, and fix the chart of one endpoint $y$. Each supporting endpoint $z$ satisfies $|z|\le r+\sqrt2\le 2r$ since $r\ge\sqrt2$. A root $x$ contributing to $e$ lies within $3r$ of $y$ by \step{P20} and \step{P26}. Conversely a candidate lattice root in the chart at $y$ is within $2r$ of the origin, so its image is within $3r$ of $y$. Every such root is active and retains this shell, since
\[
 \rho_x\ge (4K-3)r\ge K\max\{2,r\}.
\]
Match $0$ in the chart at $x$ with $\Phi_y^{-1}(x)$, which exists by \step{P21}. Each target in the radius-$2r$ reference patch can be reached by a basis path of length at most $2\sqrt6\,r$. Along it the stars stay within physical distance $7r$ of $x$ and $10r$ of $y$, since $(2\sqrt6\,r+1)(1+\alpha)<7r$. We have $R_y\ge4r$ and $R_x\ge(4-3/K)r$. Hence \step{P20}--\step{P23} give coverage and full stars in both charts. Transporting the shell and its supporting edges along the paths in either direction lifts each ideal contribution to an actual one and pulls every actual contribution back to the ideal list. The agreement in \step{P22} makes the correspondence one-to-one, including the shell directions. Equivariance gives $A_r(e)=t_r$.

\st{P33}{Boundary stress discrepancy}
At most $Cr^3 b$ contacts fail the $4Kr$-depth condition, carrying ideal weight at most $Cm_r r^4 b$. Likewise, any active root contributing to such a contact lies within $(4K+4)r$ of $B$; there are at most $Cr^3 b$ such roots, each emitting total absolute weight $\le Cm_r r$ across the radius-$r$ shell (\step{P26}). Hence, even for shells retained nowhere,
\[
 \sum_{e\in\mathcal E}|A_r(e)-t_r|\ \le\ C m_r r^4 b.
\]
Multiplying by $|d_e|\le\alpha$ and $|V'(r)|$ and summing over $r>1$ yields boundary discrepancy at most $C(\alpha^{5/4}+\alpha^2\sum_{|v|\ge2}|v|^{-5})b\le C'\alpha^{5/4}b$. (Notice that in Goel's path-based remainder~\cite[Sections~4.2--4.3]{G}, a common dyadic majorant $m_D\gtrsim\alpha D^{-8}$ for $V,V',V''$ makes $\sum_D D^{12}m_D$ diverge on \step{P06}; here \step{P30} pairs local squared strain directly with the individual derivative decay rates.)

\st{P34}{Omitted far tails}
At any active root $x$, unretained noncontact partners satisfy $|y-x|\ge(1-C\alpha)R_x>q$ by \step{P20}--\step{P23}, so the physical sum over these partners and the ideal sum over $|v|>R_x$ cost at most $C\alpha R_x^{-5}$ (\step{P04}). Grouping active roots into dyadic depth shells $2^j\le R_x<2^{j+1}$ (containing at most $C_K 2^{3j}b$ sites) and summing $j\ge1$ bounds their combined tail error by $C\alpha b$; tails beyond $q$ for roots in $\mathcal C$ likewise cost at most $C\alpha b$.

\st{P35}{Shallow middle range on the collar}
For roots in $J$, actual minus ideal outgoing noncontact energy up to radius $q$ costs at most $C\alpha^{1/4}|J|$. For roots in $G\cap\mathcal C$, \step{P11}, \step{P14}, and \step{P03} yield $m(x)\Delta+O(\alpha^{5/4})$ per site. Because $m(x)=0$ on $G\setminus\mathcal C$, \step{P15} and $\sqrt\alpha\le\Delta\le C\alpha^{1/4}$ give the outgoing collar lower bound
\[
 2\sqrt\alpha\,h-C\alpha^{1/4}M-C\alpha^{5/4}b.
\]

\section{Coercivity assembly and surface scaling}\label{sec:assembly}

\st{P36}{Contact expansion and first-order stress cancellation}
Working with $2(E(X)-Ne_*)$ and denoting by $U_x$ the outgoing noncontact energy from $x$ minus $\sum_{|v|>1}V(|v|)$, we have the exact identity
\[
 2(E(X)-Ne_*)=12N+2\sum_{e\in\mathcal E}V(1+d_e)+\sum_{x\in X} U_x.
\]
Since $12N-2|\mathcal E|=M$, the supporting quadratic in \step{P01} bounds the first two terms below by $M+2p\sum_{e\in\mathcal E}d_e+2\kappa Q$. Splitting $U_x$ according to the retained reference displacements $1<|v|\le R_x$ on active roots (\step{P30}--\step{P34}) and at $q$ on $\mathcal C$ (\step{P34}--\step{P35}) replaces the retained linear stress by $(\sum_{r>1}t_r V'(r))\sum_{e\in\mathcal E}d_e$. Lattice stationarity $\sum_{v\ne0}|v|V'(|v|)=0$ reads precisely $12p+6\sum_{r>1}t_r V'(r)=0$, cancelling $\sum_{e\in\mathcal E}d_e$ identically. The two orientations of a physical pair may belong to different lists. The summation is over outgoing terms throughout. The shell sum converges absolutely by \step{P03}--\step{P04} and \step{P31}.

\st{P37}{Uniform coercivity on separated sets}
Combining \step{P30}--\step{P36} gives
\[
 2(E(X)-Ne_*)\ \ge\ M+2\kappa Q+2\sqrt\alpha\,h-C\alpha^{1/4}(M+Q)-C\alpha b.
\]
Having fixed the geometric tolerances, $L_0$, and $K$ prior to $\kappa$, we use $b\le C_{L_0}M+h$ and choose $\alpha_0(\kappa)>0$ small enough that $C\alpha^{1/4}$ and $C\alpha$ are absorbed into $M$, $2\kappa Q$, and $2\sqrt\alpha\,h$, yielding $c_1(\kappa)>0$ such that for every nonempty finite $X$ with pair distances strictly greater than $1-\alpha$,
\[
 E(X)-Ne_*\ \ge\ c_1(M+\sqrt\alpha\,h+Q).
\]

\st{P38}{Surface deficiency lower bound}
Assume $X$ is finite and nonempty, with pair distances strictly greater than $1-\alpha$. Let $\Omega=\bigcup_{x\in X}\overline{B(x,1)}$. Every point $y\in\partial\Omega$ lies at distance~$1$ from at least one generating site $x\in X$ and at distance $\ge1$ from all sites in $X$; adjoining $y$ adds a valid contact to $x$, so \step{P08} forces $x\in D$ (in particular $D\ne\varnothing$). Goel's \texttt{Exposed.lean} and \texttt{Projection.lean}~\cite{GP} already combine coordinate exits and a three-projection bound. See also Shi~\cite[\S6]{Y} for BCC and Bezdek~\cite{B} for contact numbers. Counting distinct witnesses at opposite exits on a fine grid (Section~\ref{sec:surface-grid}) gives
\[
 M\ \ge\ |D|\ \ge\ \frac{(1-\alpha)^2}{4}N^{2/3}.
\]
Combining this bound on the pruned remainder $X'$ of \step{P07} with $(N-m)^{2/3}+m\ge N^{2/3}$ establishes the lower bound $cN^{2/3}$ of Theorem~\ref{thm:main} for arbitrary $N$-point sets.

\st{P39}{Matching upper bound}
Set $n=\lfloor N^{1/3}\rfloor$. In the basis coordinates of \step{P18}, an $n\times n\times n$ lattice box loses at most $n^2\sqrt6|v|$ outgoing partners for each displacement $v\in L$, producing excess $O(n^2)$ by \step{P04}. Appending $N-n^3=O(n^2)$ sites from the $(n+1)^3$ box alters the energy by $O(1)$ per added site by absolute summability, giving $\inf_{|X|=N}E(X)-Ne_*\le CN^{2/3}$ for every $N\ge1$.

\section{Thermodynamic limit and periodic uniqueness}\label{sec:periodic}

\st{P40}{Convergence on closed FCC balls}
For $X_R=L\cap\overline{B(0,R)}$ and each fixed $v\in L\setminus\{0\}$, sites losing $x+v$ lie in the annulus $R-|v|<|x|\le R$; packing disjoint radius-$1/3$ balls gives $O_v(R^2)$ lost partners against $|X_R|\asymp R^3$ (via an inscribed basis box of side $\lfloor R/3\rfloor$). Since the lost fraction lies in $[0,1]$ and $|V(|v|)|$ is summable (\step{P04}), dominated convergence gives $|X_R|^{-1}E(X_R)\to e_*$.

\st{P41}{Periodic energy and short-pair exclusion}
Let $P\subset\R^3$ be the union of $k\ge1$ distinct cosets $p_i+A\Z^3$ under an invertible period matrix $A$. Positive minimum distance gives absolute convergence of
\[
 e(P)=\frac1{2k}\sum_{i=1}^k\sum_{y\in P\setminus\{p_i\}} V(|y-p_i|),
\]
where moving a representative by a period just reindexes its sum. Each presentation lattice has finite index in the full group of periods, since the image of a single site modulo that lattice distinguishes period cosets. Intersecting two presentation lattices gives a common refinement. Refining repeats every row equally often and preserves the mean.

Place the representatives in a common half-open fundamental parallelepiped and take boxes of $n^3$ such cells. The missing fraction for each fixed displacement tends to zero. Dominated convergence gives $e(P)$ as the limit of the box energies per site. The finite lower bound in \step{P38} gives $e(P)\ge e_*$. Suppose a pair of distinct sites $p_i,p_j+Az$ has distance at most $1-\alpha$. Choose an integer $m>\|z\|_\infty$. Translating this pair by $Am\Z^3$ produces $n^3/m^3+O(n^2)$ disjoint copies inside the box. Even for $i=j$ the two endpoints belong to distinct residue classes since $0\ne z\notin m\Z^3$. At least one vertex of each copy is deleted in \step{P07}. Applying the finite lower bound to the remainder rules out equality.

\st{P42}{Periodic rigidity}
Assume $e(P)=e_*$, so all pair distances in $P$ are strictly greater than $1-\alpha$. If any site were deficient or any contact had $d_e\ne0$, periodicity would replicate that defect at positive density in $n^3$ boxes, contradicting $e(P)=e_*$ via \step{P37}. Thus every site is full with exact unit contacts; beyond a fixed boundary layer of thickness $O(1)$ cells (losing $O(n^2)$ sites even for skew $A$), every box site belongs to $G$, and \step{P37} likewise excludes hexagonal stars ($H=1$). With pure cubic stars everywhere and zero strain, \step{P11}--\step{P12} and \step{P17} propagate one exact isometric copy of $L$ across all generating steps, while the FCC covering radius $1/\sqrt2$ precludes additional sites in $P$. Conversely, every Euclidean isometric copy $p+R(L)$ has outgoing sum $2e_*$ at each site, hence $e(P)=e_*$ (confirming a posteriori that unit scale minimizes over all FCC dilations). Deleting a single atom from $L$ illustrates why naive density-averaged uniqueness fails over arbitrary infinite sets.\hfill$\square$

\section{Simplicial mesh compatibility and exact axial cost}\label{sec:mesh}

We record the algebraic compatibility check used in the formalization of \step{P24} on the half-grid $2^{-1/2}\Z^3$. Call $x=2^{-1/2}z$ ($z\in\Z^3$) \emph{even} or \emph{odd} according to the parity of $z_1+z_2+z_3$; even nodes form $L$, and odd nodes are octahedral centroids (since $z_1^2+z_2^2+z_3^2=4$ holds only for signed permutations of $(2,0,0)$), where $\widetilde w$ assigns the mean of the six coordinate-adjacent even vertices.

\head{Cube subdivision and face agreement}
Orienting each unit grid cube from an even corner with unscaled coordinates $(a,b,c)\in[0,1]^3$, points with $a\ge b+c$ lie in the corner simplex $\{000,110,101,100\}$ with barycentric weights $(1-a,b,c,a-b-c)$ (and symmetrically for the other two permutations), points with $a+b+c\ge2$ lie in $\{110,101,011,111\}$ with weights $(1-c,1-b,1-a,a+b+c-2)$, and the remaining central region is the unit regular tetrahedron $\{000,110,101,011\}$ with weights
\[
 1-\tfrac12(a+b+c),\quad \tfrac12(a+b-c),\quad \tfrac12(a+c-b),\quad \tfrac12(b+c-a).
\]
To check well-definedness across arbitrary simplex intersections, set $h(x)=1/2$ at even nodes, $h(x)=0$ at odd nodes, and $B_{xy}=|x-y|^2-h(x)-h(y)$. Distinct grid nodes satisfy $B_{xy}\ge0$, with $B_{xy}=0$ on every edge of every allowed simplex. If two simplices represent the same point with weight difference $d_x$ ($\sum_x d_x=0$, $\sum_x d_x x=0$), expanding $|\sum_x d_x x|^2=0$ gives $\sum_{x,y}d_x d_y B_{xy}=0$. Off-diagonal terms with $d_x d_y>0$ occur within one simplex ($B_{xy}=0$), those with $d_x d_y<0$ satisfy $d_x d_y B_{xy}\le0$, and the diagonal terms are $-2h(x)d_x^2\le0$. Hence $d_x=0$ at every even node, at most one odd node can survive (since distinct odd nodes have $B_{xy}\ge1/2>0$), and $\sum_x d_x=0$ forces $d_x\equiv0$ (also proving affine independence on each simplex).

\subsection{Exact minimax reconstruction along a cubic axis}\label{sec:axial}

Fix $a=(1,0,0)$ and consider $v=n\sqrt2\,a\in L$ ($n\in\Z$, $n\ge1$, $r=|v|=\sqrt2\,n$). For any finite unit-edge representation $L_v=\sum_e c_e L_e$ indexed by distinct unoriented unit edges, without support or symmetry constraints, write $M=\sum_e|c_e|$ and $B=\max_e|c_e|$.

\begin{proposition}[Exact axial reconstruction costs]\label{prop:axial}
Every finite unit-edge representation of $L_v$ for $v=n\sqrt2\,a$ ($n\ge1$) satisfies
\[
 M\ge 3r,\qquad M+8B\ge 3r+2\sqrt2,
\]
and both equalities are attained simultaneously ($M=3r$, $B=\sqrt2/4$) by a representation supported within distance $1/\sqrt2$ of $[0,v]$.
\end{proposition}

\begin{proof}
Testing against the linear field $w(x)=4(x\cdot a)a-x$ gives $L_ew=4(d\cdot a)^2-1\in\{\pm1\}$ on every unit FCC edge direction $d$ (whose two nonzero coordinates have magnitude $1/\sqrt2$) while $L_vw=3r$, proving $M\ge3r$. Modifying $w$ solely at the origin to $w(0)=-2\sqrt2\,a$ increases $L_vw$ to $3r+2\sqrt2$, leaves edges non-incident to~$0$ with $|L_ew|=1$, gives $L_ew=-1$ on the four directions with $d\cdot a=-1/\sqrt2$ and the four with $d\cdot a=0$, and gives $L_ew=3$ on the four with $d\cdot a=1/\sqrt2$, yielding $3r+2\sqrt2\le M+8B$.

For attainment, chain the $n$ consecutive regular octahedra with apices $k\sqrt2\,a,(k+1)\sqrt2\,a$ ($0\le k<n$) and equatorial vertices at offsets $\pm e_2/\sqrt2,\pm e_3/\sqrt2$ from each midpoint, assigning $+b$ to the eight spokes and $-b$ to the four equatorial rim edges with $b=\sqrt2/4$:
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,scale=.87,line join=round]
\definecolor{rust}{HTML}{BA5327}
\foreach \i in {0,1}{
  \begin{scope}[xshift=\i*3.65cm]
  \coordinate (l) at (0,0);
  \coordinate (r) at (3.65,0);
  \coordinate (u) at (1.825,1.04);
  \coordinate (b) at (1.825,-1.04);
  \coordinate (q) at (1.30,-.32);
  \coordinate (p) at (2.35,.32);
  \draw[sea,line width=.9pt,densely dashed] (l)--(p)--(r);
  \draw[rust,line width=1.15pt,densely dashed] (b)--(p)--(u);
  \foreach \m in {u,q,b} \draw[sea,line width=.9pt] (l)--(\m)--(r);
  \draw[rust,line width=1.15pt] (u)--(q)--(b);
  \foreach \m in {u,p,q,b} \fill[ink] (\m) circle (1.65pt);
  \end{scope}}
\foreach \x/\n in {0/0,3.65/{\sqrt2\,a},7.3/{2\sqrt2\,a}}{
 \fill[ink] (\x,0) circle (2.45pt);
 \node[below,ink,font=\small] at (\x,-.11) {$\n$};}
\draw[sea,line width=1.35pt] (8.15,.34)--(8.9,.34) node[right,ink,font=\small] {$+b$ on eight spokes};
\draw[rust,line width=1.35pt] (8.15,-.34)--(8.9,-.34) node[right,ink,font=\small] {$-b$ on four rim edges};
\end{tikzpicture}
\end{center}
At each equatorial offset $z$, the two spoke contributions $+2bz$ cancel the two rim contributions $-2bz$, while at the apices $4b/\sqrt2=1$ telescopes along the chain. Since consecutive octahedra share only apices (no edges), $M=12nb=3r$, $B=b=\sqrt2/4$, and every vertex lies within $1/\sqrt2$ of $[0,v]$.
\end{proof}

\section{Comparison with earlier work and scope}\label{sec:earlier}

\head{The pairwise question}
Flatley and Theil~\cite[\S2.1]{FT} propose Conjecture~2.2 as a possible route to removing the triplet term. The conjecture concerns two touching sites, each with twelve neighbours. A formal proof has been announced by \texttt{@bigdog69-lab}~\cite{FN}. Sections~\ref{sec:hales-gap}--\ref{sec:hales-equator} use its two spherical estimates to classify packings with twelve contacts at \emph{every} site. We claim no priority for the local conjecture. Theorem~\ref{thm:main} is a pairwise counterpart to Theorem~1.1 and the periodic part of Corollary~1.3 of~\cite{FT} for the modified well in \step{P01}. It includes two-sided surface bounds and rests on the uniform estimate \step{P37}.

Theil and Harris~\cite{TH} announced a three-dimensional pair theorem. We found no published proof of that announcement. We know Harris's thesis~\cite{Ha} from its citation in~\cite{FT}. The later article~\cite{FT} retains a three-body interaction. S\"ut\H{o}~\cite{Su} treats oscillating forces at a prescribed density. A finite-range periodic construction appears in~\cite{S}.

\head{Free clusters and periodic comparisons}
Nilsson~\cite{N1,N} constructs smooth pair models selecting FCC in free space. The elementary bump and well comparison in the first example of \step{P06} occur in~\cite{N1}. The continuation~\cite[\S8]{N} permits an infinite attractive tail flat near distant shells. The second example of \step{P06} has $V'(r)>0$ at \emph{every} shell radius $r>3$. The force at unit distance balances the total distant stress. This example illustrates what \step{P01} permits. Infinite range is optional.

Goel~\cite[Theorems~1.1--1.3]{G} obtains surface-order bounds for free clusters with a steep attractive interaction selecting relaxed HCP, and FCC results in other pressure or density regimes. We use his local patches, cell arguments, stacking calculation and stress comparison. Shi~\cite[Theorem~1 and \S6]{Y} gives two-sided $N^{2/3}$ bounds above BCC bulk energy for free clusters with radial pair forces. We claim no priority for pair-only selection or for surface-order bounds in pair-only models.

Sun~\cite[\S2.2, (2.3), Theorem~3.1]{XS} treats finite-range interactions with a hard core. On flat tori with sufficiently large shortest period, a volume-corrected grand energy for the regular part controls bad sites and squared mismatches of good stars. At the equilibrium chemical potential and zero pressure the periodic minimizers of grand energy per volume are the vacuum and rigid images of the equilibrium FCC crystal. The attractive perturbation in~\cite[\S3.2, (3.6)]{XS} gives a defect penalty proportional to its strength. The preprint also addresses freezing at positive temperature. Our estimate \step{P37} compares separated finite sets directly with $Ne_*$ at zero temperature, with no confining cell or volume term. For fixed $\kappa$, the constants are uniform over \step{P01} for sufficiently small $\alpha$.

For other short wells Sun~\cite[Theorems~1.1--1.3]{XS2} reports thermal FCC selection from ground states degenerate among Barlow stackings. The same preprint reports relaxed HCP selection for Mie exponents $m>n\ge200$ with $m\ge2n$ or $n\ge1000$. For the repulsive Gaussian core at prescribed low density, Vaseghi~\cite[Theorems~1 and~4]{SV} gives periodic FCC uniqueness and a weighted estimate for defects, strain and HCP stars. Yates~\cite[(30)]{BY} controls defects, interior HCP stars and strain in a finite-sample inequality with pressure and a negative boundary allowance. Theorem~1.2 there fixes density.

\head{Reconstruction and summability}
Theil~\cite{Th} and B\'etermin, De Luca and Petrache~\cite{BDP} give planar precedents. In the square-lattice charts of~\cite[proof of Proposition~4.8, (4.15)]{BDP} the length error is at most three times a sum of $O(r)$ short-bond errors within distance four of the deformed segment. These bonds include diagonals. For aggregate first variations along paths see also Sun~\cite[\S3.5]{XS} and Vaseghi~\cite[\S\S5.2--5.4]{SV}.

Yates~\cite[Lemma~5.1, (22)]{BY} gives an exact equivariant representation of first variations of squared lengths, with signed coefficient sum $r^2$ and absolute mass $O(m^3)$ in graph radius $m$. At unit nearest-neighbour spacing the identity reads $2rL_v=\sum_e 2c_e L_e$. Dividing by $2r$ and taking $m=O(r)$ gives signed sum $r$ and the upper bound $O(r^2)$ on absolute mass. Theorem~\ref{thm:recon} gives three bounds simultaneously for each chord. Only unit edges in the radius-$\sqrt2$ tube occur, their individual coefficients are bounded, and their total absolute mass is $O(r)$. Dilation proves optimality of the last order. Proposition~\ref{prop:axial} gives exact costs in one direction.

Flatley and Theil~\cite[\S\S4--6]{FT} already combine geometric rigidity, tail localization and reflected paths. See also~\cite{L} on cell strain. The divergence in \step{P33} concerns one estimate. Goel's path calculation~\cite[Lemma~2.4]{G} uses a scale-dependent strain threshold $E\le cD^{-3}$. In the boundary count, even a quadratic mass bound with ball rigidity would yield the summable weight $r^3r^2r^{-9}=r^{-4}$ per vector. The contribution here is the joint geometric estimate and its use with the local squared-strain bound and the uniform free-space comparison.

Mechanically, \step{P25} resolves an axial load into bar forces. Compare Maxwell's signed sum~\cite{M}, truss optimization~\cite{K}, linearized edge metrics~\cite{C} and bond integration~\cite{OS,Sh}. For nonnegative completely monotone functions of squared distance, the triangular lattice minimizes the lower energy per particle among locally finite planar sets of density one measured in centred disks~\cite{T}. Here $V(1)=-1$. All close-packed stackings have triangular layers, so a single-layer comparison misses the distinction in \step{P14}.

\section{Lean 4 verification and discharged geometric inputs}\label{sec:lean}

The companion uses Lean~4.37.1 and Mathlib at \texttt{58f6e1ab}. The main theorem has no external mathematical hypothesis. The declaration audit of all 645 modules permits only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\head{Formal targets and attributions}
For Theorem~\ref{thm:recon}, \texttt{Fcc.reconstructionProof} constructs the equivariant coefficient family for all $v\in L$ with $|v|>1$, \texttt{Fcc.dilation} proves the universal lower bound $\sum_a c_a=r\le\sum_a|c_a|$, and \texttt{Fcc.axialOptimal} proves Proposition~\ref{prop:axial}. For Theorem~\ref{thm:main}, \texttt{Fcc.mainProof} proves \texttt{Fcc.mainClaim} (summability, two-sided $N^{2/3}$ infimum bounds for all $N\ge1$, closed-ball convergence, and periodic uniqueness across all invertible period maps and valid finite motifs), \texttt{Fcc.coerciveProof} proves \step{P37}, \texttt{Fcc.nonemptyProof} proves the second smooth construction in \step{P06}, and \texttt{Fcc.necessaryWidth} gives $\alpha<56/10^9$. The historical comparison in \step{P05}, the first bump example in \step{P06} and the common-refinement explanation in \step{P41} are written arguments. The formal periodic theorem quantifies directly over all valid presentations.

The formalization adapts Dave Goel's Lean code for passing from classified stars to a Barlow stacking~\cite{G}, Marek Wrzos's implementation of Musin's method (Section~\ref{sec:kissing}), Sergio Conti's rigidity development and the underlying work of Scott Armstrong and Julia Kempe (Section~\ref{sec:fjm}), and the four-neighbour certificates~\cite{FN}. OpenAI Codex assisted with proof development, formalization, literature comparisons, writing and verification. Anthropic Claude assisted with review and suggested the numerical width restriction. Google Gemini assisted with editing, typesetting and attribution.

\subsection{How the formal proof implements the argument}\label{sec:lean-diff}

In \step{P09}, the formal proof passes to a translated limit of finite configurations along a free ultrafilter. Goel's \texttt{barlow\_of\_stars} identifies the limit as a single stacking. Both inclusions of the radius-$12$ match then follow. For \step{P11}, face-to-face rigid fits propagate outward across nested finite vertex levels. Once the sets of fitted vertices at two successive tolerances coincide, checking adjacent-layer shifts extends each fitted triangle to all neighbours of its centre, and inward steps reduce squared distance (averaging three inter-layer steps off height zero, or stepping within $30^\circ$ of the inward ray on layer zero to drop squared radius by $\ge\sqrt3-1$).

On continuum balls, \texttt{Fcc.poincareProof} establishes the piecewise-affine ball Poincar\'e inequality directly with constant~$32$ by integrating chord endpoint differences over ball pairs and changing variables on each half-chord at volume factor $\le8$. The following steps describe the formal route.
\begin{enumerate}[label=(\arabic*),topsep=2pt,itemsep=2pt,leftmargin=20pt]
\item In \step{P12}, Lean anchors one vertex and minimizes the sum of squared residuals over proper rotations. Compactness gives a uniform lower bound for the linearized length map on residuals satisfying the normal equations. This permits absorption of the quadratic error.
\item In \step{P21}, an atom within distance $T/4$ of the centre but outside the union of closed unit balls about chart images gives a frontier point on the segment from a nearest image. That point is one unit from the image. The exposure argument of \step{P38} would make this full interior site deficient. Inside the union, contact coverage suffices. Only exposure is used here.
\item For \step{P28}, the code inscribes disjoint fixed-radius balls inside incident tetrahedra near the quarter-points of distinct unit edges and bounds $\delta_vW$ via a basis path of $\le\sqrt6\,r$ steps and Cauchy--Schwarz (retaining the $\sqrt2$ tube in Theorem~\ref{thm:recon}).
\item For \step{P38}, \texttt{Fcc.mainProof} uses the coordinate exits and three projections of Goel's \texttt{Exposed.lean} and \texttt{Projection.lean}~\cite{GP}. Labels $\lfloor 2x_i\rfloor$ give $25|D|\ge N^{2/3}$. The separate \texttt{Fcc.surfaceProof} gives the coefficient in Section~\ref{sec:surface-grid} by counting both exits.
\item For equality in \step{P41}--\step{P42}, Lean assigns a nonnegative site cost for deletion, deficiency, interior HCP type and squared strain. For each finite patch and each positive tolerance, averaging gives a common period shift into a large cut with total cost on the shifted patch below that tolerance. With exact patches of unbounded radius at one site, a single orientation recurs among the finitely many images of three independent lattice vectors. This gives both global inclusions.
\end{enumerate}

\subsection{The three-dimensional kissing bound}\label{sec:kissing}

For a separate Lean proof via a three-point certificate see~\cite{AZ}. We adapt Marek Wrzos's Lean formalization (\href{https://github.com/Pendzoncymisio/kissing-number-lean/tree/2e403b0d1afe84f41a90cb77d926bc31666a8972}{\texttt{kissing-number-lean}}) of Musin's positive-definite kernel method~\cite{Mu}, retaining his spherical cap reduction, degree-five majorant, and $\le2$-point cap cases. We replace the bounds for caps containing three or four points. For $N$ unit vectors at mutual distances $\ge1$, summing the kernel over ordered pairs gives at least $N^2$, with diagonal $10.11$ per row and positive off-diagonal contributions restricted to an antipodal cap of at most four points $v_i$ with axial projections $c_i=0.59+0.41x_i$ ($0\le x_i\le1$). Bounding each cap entry by Wrzos's polynomial
\[
 10^6P(x)=131550023-944972542c+2712544477c^2-3882355724c^3+2760056463c^4-774046303c^5
\]
(and padding a triple by $x_4=0$ since $P(0)>0$), it suffices to show $\sum_{i=1}^4 P(x_i)\le2.889$, so each row sum is $<13$ and $N\le12$. Setting $S=\sum x_i$ and $Q=\sum x_i^2$, projecting $\sum x_i v_i$ onto the axis with off-diagonal inner products $\le1/2$ yields
\[
 G(S,Q)=Q+S^2-2(0.59S+0.41Q)^2\ge0.
\]
For $S\le1$, $P(x)\le2.82x+0.007$ suffices. For $S\ge1$, $G$ decreases in $Q\ge0.5$ and excludes $S\ge2$ via $Q\ge S^2/4$. Substituting the piecewise linear upper bounds
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
Range of $S$ & $[1,1.34]$ & $[1.34,1.70]$ & $[1.70,2]$\\
\midrule
Upper bound on $Q$ & $1-0.27(S-1)$ & $0.9075+0.04(S-1.34)$ & $0.922+0.16(S-1.70)$\\
\bottomrule
\end{tabular}
\end{center}
into $G$ yields convex quadratics nonpositive at the endpoints. On $[1.34,1.70]$ and $[1.70,2]$, summing $P(x)\le 3.4x^2-0.2x+0.017$ and $P(x)\le 4x^2-0.74x+0.081$ gives at most $2.8855$ and $2.754$. On $[1,1.34]$, $P(x)\le2.12x+0.007$ handles $\max x_i\le0.68$; when some $u=x_i\in[a,b]\subset[0.68,1]$, the remaining three coordinates lie in $[0,1.34-a]$ where $P(x)\le Cx^2+0.007$ with
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$[a,b]$ & $[.68,.75]$ & $[.75,.80]$ & $[.80,.84]$ & $[.84,.88]$ & $[.88,.92]$ & $[.92,.96]$ & $[.96,1]$\\
\midrule
$C$ & $3.04$ & $2.89$ & $2.77$ & $2.67$ & $2.57$ & $2.48$ & $2.39$\\
$\lambda$ & $1.00$ & $0.27$ & $0.30$ & $0.33$ & $0.35$ & $0.37$ & $0.39$\\
\bottomrule
\end{tabular}
\end{center}
Interpolating the remaining sum of squares between $(S-u)^2$ and $1-0.27(S-1)-u^2$ reduces to checking
\[
 P(u)+0.021+C\big\{\lambda(S-u)^2+(1-\lambda)(1-0.27(S-1)-u^2)\big\}\le 2.889
\]
at the convex endpoints $S\in\{1,1.34\}$; all $25$ univariate inequalities have positive degree-$5$ Bernstein coefficients across $40$ rational subintervals (\texttt{FccCapBounds}).

\subsection{Scale-uniform rigidity transfer on balls}\label{sec:fjm}

We derive \texttt{Fcc.rigidityProof} from Sergio Conti's Lean proof~\cite{Co} (\href{https://github.com/sergioconti/rigidity/blob/c67183651842cb267e2e4c786532ad6e18a03543/Rigidity/FJMAffine.lean}{\texttt{Rigidity/FJMAffine.lean}}, incorporating Sobolev/extension modules from Scott Armstrong and Julia Kempe's~\cite{AK} \href{https://github.com/scottnarmstrong/DeGiorgi}{\texttt{DeGiorgi}} library) of the $p=2$ rotation estimate of~\cite{FJM}: on a bounded connected Lipschitz domain $B$ for $v\in W^{1,2}(B;\R^3)$ with weak Jacobian $J$, there exists $Q\in\SO$ with $\int_B\|J-Q\|_F^2\le C\int_B\dist_F(J,\SO)^2$, where $C$ depends only on the Lipschitz graph slope and diameter-to-chart ratio.

\head{Scale-invariant ball charts and weak-Jacobian transfer}
For $B=B(a,t)$ with $t>0$ take $\varepsilon=t/2$. Any two points of $B$ have distance strictly less than $4\varepsilon$. At $x\in\partial B$ put $\nu=(x-a)/t$, $b(y)=\nu\cdot y$ and $Py=y-b(y)\nu$. The graph function
\[
 f(y)=b(a)+\sqrt{t^2-\min\{\|P(y-a)\|,t/2\}^2}
\]
is globally $1$-Lipschitz since $r\mapsto\sqrt{t^2-r^2}$ has absolute derivative at most $1/\sqrt3$ on $[0,t/2]$. Within $\varepsilon$ of $x$ we have $b(y-a)>t/2$ and $\|P(y-a)\|<t/2$. Thus $b(y)<f(y)$ characterizes membership in $B$ there. The same chart parameters $1,4$ work for every ball.

Partitioning chords in $B$ among the closed convex simplices gives a Lipschitz bound on $u|_B$, including along shared faces. Extend it to a Lipschitz map $v$ on $\R^3$. Its weak Jacobian on $B$ agrees almost everywhere with $Du$. For the integrable majorant $g$ in the ball hypothesis, at almost every point take a proper rotation $S$ witnessing $\|Du-S\|_{\mathrm{op}}^2\le g$. Pointwise there,
\[
 \dist_F(Dv,\SO)^2\le\|Dv-S\|_F^2\le3\|Du-S\|_{\mathrm{op}}^2\le3g .
\]
Only the measurable distance and the majorant need integration. This gives the uniform constant $\max\{1,3C\}$ without a measurable choice of $S$.

\subsection{From local four-neighbour certificates to an exact spectral gap}\label{sec:hales-gap}

For Hales's classification~\cite[Theorem~1]{H} we use two estimates for any $12$-point set $S\subset S^2$ at mutual distances at least one. Following the formulation of the four-neighbour problem by \texttt{@nlhoahiep}, \href{https://github.com/lefttosolve2/open-math-agents/pull/355617}{\texttt{@drdedge}} gave these two statements and the reduction for Conjecture~2.2. We adapt the formal proofs by \texttt{@bigdog69-lab} with OpenAI Codex~\cite{FN}.
\begin{itemize}[leftmargin=18pt,topsep=3pt,itemsep=2pt]
\item \textbf{Local count (\texttt{ContactCount}):} For every $e\in S$, at least four $u\in S\setminus\{e\}$ satisfy $8u\cdot e\ge1$ ($17{,}161$ interval pairs; $206{,}324$ binary splits; $206{,}328$ leaves).
\item \textbf{Open annular cover (\texttt{CoverAnnulus}):} Whenever $1<|y|^2\le7/4$, some $w\in S$ satisfies $2y\cdot w>|y|^2$ ($49{,}729$ interval pairs; $4{,}694{,}773$ binary splits; $4{,}694{,}777$ leaves).
\end{itemize}
Now let $X\subset\R^3$ have separation~$1$ and $12$ unit contacts at every site. If $b,c\in X$ had $1<|c-b|^2\le7/4$, applying the open cover to $y=c-b$ at $b$ would produce a contact $b+w\in X\setminus\{c\}$ with $|c-(b+w)|<1$, a contradiction. Applying this global gap to pairs $a+u,a+v$ in the unit contact star $S$ at $a\in X$ forces $|u-v|^2=2-2u\cdot v\notin(1,7/4]$, so every distinct $u,v\in S$ satisfy
\[
 u\cdot v=\tfrac12\qquad\text{or}\qquad u\cdot v<\tfrac18,
\]
upgrading the local count to at least four \emph{exact} unit contacts per vertex within $S$.

\subsection{Four contacts on a circle and exclusion of the exceptional gap}\label{sec:hales-circle}

The classification also follows from Flatley, Tarasov, Taylor and Theil~\cite{FTTT}, restated in~\cite[Theorem~3.5]{FT}. At least four contacts at each of twelve vertices give at least $24$ undirected tangencies, the maximum, with only the two stated extremizers. Our Lean argument uses the extra gap from Section~\ref{sec:hales-gap} to give a different proof of the case needed here.

At $v\in S$, pick a contact $u\in S$ ($u\cdot v=1/2$) and $n\perp u,v$ with $|n|=\sqrt3/2$. All contacts of $v$ in $S$ lie on the circle $T(v,u,n,t)=\cos t\,u+\tfrac12(1-\cos t)v+\sin t\,n$, along which angular separation $t$ corresponds to inner product $(1+3\cos t)/4$. Setting $A=\arccos(1/3)$, $B=\arccos(-1/6)$, and $D=\pi-A$, the spectral gap forces every positive circular gap between four selected contacts (including $u$) to equal $A$ or exceed $B$ (and lie below $\pi$ since $3A>\pi$). Comparing cosines via $\cos(4A)=17/81$, $\cos(3B)=13/27$, and $\cos(2A+B)=(7-4\sqrt{70})/54$ gives
\[
 5A<2\pi<4A+B,\qquad A+3B>2\pi,\qquad 2A+B>\tfrac{4\pi}{3}.
\]
Thus either two gaps equal $A$ and the remaining two (\emph{ordinary}) gaps sum to $2D$ and lie in $(B,2\pi/3)$, or three gaps equal $A$ and the fourth is $G=2\pi-3A$; since every gap is $<A+B$ and $\ne2A$, no fifth contact can split any gap, so every vertex has exact degree~$4$ in $S$.

To exclude $G$, note that if the first gap from $u$ at $v$ in direction $n$ exceeds $B$, then so does the first gap from $v$ at $u$ in direction $n$ (otherwise $T(u,v,n,A)=T(v,u,n,A)$ would split the first gap). If $d=T(v,u,n,G)$ terminates a $G$-gap at $v$, let $m=\sin G\,(u-v/2)-\cos G\,n$ point back toward $u$, so the first contacts from $v$ on the circles at $u$ and $d$ have angles $x,y\in(B,2\pi/3)\cup\{G\}$. In coordinates $v=(0,0,1)$ and $u,d=(\sqrt2/6,\pm5/6,1/2)$ ($\cos G=-23/27$, $\sin G=10\sqrt2/27$), these contacts are $P(x)$ and the $y_2$-reflection of $P(y)$, where for $c=\cos t,s=\sin t$,
\[
 P(t)=\left(\frac{\sqrt2(1-c)}{12}+\frac{5s}{6},\ \frac{5(1-c)}{12}-\frac{\sqrt2s}{6},\ \frac{1+3c}{4}\right).
\]
For ordinary $t$ ($-1/2<c<-1/6$, $s>\sqrt3/2$) we have $P_1>6/7$, $0<P_2<3/7$, $|P_3|<1/8$, whereas $P(G)=(25\sqrt2/54,35/54,-7/18)$. Opposite second coordinates ensure distinctness, while their inner product is $>27/49-1/64>1/2$ if both are ordinary, $233/1458\in(1/8,1/2)$ if both equal $G$, and $(-188-64c+320\sqrt2s)/648\in(1/8,1/2)$ in the mixed case ($81<-188+160\sqrt6$ and $-156+320\sqrt2<324$), violating the spectral gap in every case.

\subsection{Equality of ordinary gaps and the great hexagon}\label{sec:hales-equator}

By finiteness, choose a maximum ordinary gap $x$ across all contact circles, starting at $u$ on the circle at $v$ in direction $n$, and let $y$ be the corresponding ordinary first gap from $v$ at $u$ in direction $n$. The distinct contacts $p=T(v,u,n,x)$ and $q=T(u,v,n,y)$ satisfy ($c=\cos x,e=\cos y,s=\sin x,t=\sin y$)
\[
 8p\cdot q=1+3(c+e)-3ce+6st\ >\ 1-3-\tfrac34+\tfrac{18}{4}\ =\ \tfrac74,
\]
forcing $p\cdot q=1/2$, i.e.\ $(1-c)(1-e)=2st$, so $\cos((x+y)/2)=-\tfrac13\cos((x-y)/2)\ge-1/3=\cos D$. Hence $x+y\le2D$ with equality only for $x=y$; since the complementary ordinary gap at $u$ satisfies $2D-y\le x$, we obtain $x=y=D$, so every circle has two $A$-gaps and two $D$-gaps (either alternating $ADAD$ or grouped $AADD$).

Label each contact edge of $S$ by the number $\in\{0,1,2\}$ of shared contacts of its endpoints, which counts incident $A$-gaps on either endpoint's circle:
\begin{center}
\begin{tikzpicture}[scale=.92, every node/.style={font=\small\sffamily}]
\foreach \shift/\label in {0/Alternating ($ADAD$),6.25/Grouped ($AADD$)}{
  \begin{scope}[xshift=\shift cm]
  \draw[ink!60] (0,0) circle (1);
  \draw[sea,thick] (0:1)--(180:1);
  \node at (0,-1.52) {\label};
  \end{scope}}
\foreach \ang in {0,70.53,180,250.53}{
  \fill[ink] (\ang:1) circle (2pt);
  \node[ink] at (\ang:1.24) {1};}
\foreach \ang/\num in {0/2,70.53/1,180/0,289.47/1}{
  \fill[ink] (6.25,0)++(\ang:1) circle (2pt);
  \path (6.25,0)++(\ang:1.24) node[ink] {\num};}
\foreach \ang/\letter in {35/A,125/D,215/A,305/D}
  \node[sea] at (\ang:.68) {$\letter$};
\foreach \ang/\letter in {35/A,125/D,235/D,325/A}
  \path (6.25,0)++(\ang:.68) node[sea] {$\letter$};
\end{tikzpicture}
\end{center}
Because $A+D=\pi$, edges of count $1$ on alternating circles and edges of even counts $0,2$ on grouped circles continue straight across opposite circle contacts ($u+w=v$). Starting along an even-count edge if one exists (and any edge otherwise), four opposite steps produce the regular equatorial hexagon $a,b,b-a,-a,-b,a-b$.

For the completion use Goel's \texttt{star\_of\_hex}~\cite{G}. A remaining point of horizontal radius $\rho$ has inner product at least $\rho\sqrt3/2$ with a nearest equatorial vertex. Thus $\rho\le1/\sqrt3$ and $|z|\ge\sqrt{2/3}$. On the same side of the equator, two points have horizontal inner product at most $1/2-2/3=-1/6$. A pole would be alone. Otherwise the angular separation is at least $2\pi/3$. The six points must therefore split three on each side, with equality in both the angle and radius bounds. Each triple lies over alternate midpoint directions. The lower triple uses either the same horizontal directions as the upper triple (HCP) or the complementary ones (FCC).

\subsection{Two exits give the surface coefficient}\label{sec:surface-grid}

Goel's \texttt{Exposed.lean} and \texttt{Projection.lean}~\cite{GP} use coordinate lines and three projections. We sample a fine mesh inside disjoint balls about full sites and use two distinct deficient witnesses for each projected pair. We make no claim of optimality for the coefficient $1/4$.

Let $X$ have $N\ge1$ sites separated by $>s=1-\alpha$ ($0<\alpha<1/10$ below the \step{P08} threshold), let $d=|D|$, and set $\Omega=\bigcup_{x\in X}\overline{B(x,1)}$. Define the disjoint union and scaled integer cloud
\[
 U=\bigcup_{x\in X\setminus D} B(x,s/2),\qquad
 C=\big\{(\lfloor100p_i\rfloor)_{i=1}^3:p\in U\big\}.
\]
Covering $U$ by closed side-$1/100$ cubes indexed by $C$ gives $|C|\ge100^3\vol(U)=100^3(N-d)\pi s^3/6$. For any $p\in B(x,s/2)$ ($x\in X\setminus D$), each coordinate line through $p$ intersects the compact set $\Omega$ in two extreme boundary points $y_+,y_-\in\partial\Omega$, whose generating sites $z_+,z_-$ belong to $D$ (\step{P38}) and are distinct: if $z_+=z_-=z$, the affine function $q\mapsto|q-z|^2-|q-x|^2$ would be $\le0$ at $y_\pm$ and hence at $p$, contradicting $|p-z|>s-|p-x|>|p-x|$.

Projecting $C$ onto any coordinate plane and taking the orthogonal coordinate line through a representative $p\in U$ associates at least two distinct witnesses in $D$ whose retained coordinates lie within~$1$ of $p$ (so their $\lfloor100\,\cdot\rfloor$ indices differ by at most~$100$, giving $\le201^2$ pairs per witness). Hence each planar projection of $C$ has size $m_{ij}\le201^2 d/2$, and discrete Loomis--Whitney gives
\[
 |C|^2\ \le\ m_{12}m_{13}m_{23}\ \le\ \left(\frac{201^2 d}{2}\right)^3.
\]
If $d<s^2N^{2/3}/4$, then $d<N/4$ and $\pi>3$ yield $100^6(3/8)^2s^6N^2<|C|^2<(201^2/8)^3s^6N^2$, contradicting $140{,}625{,}000{,}000>129{,}000{,}000{,}000$ and proving $|D|\ge(1-\alpha)^2N^{2/3}/4$ (\texttt{Fcc.surfaceProof}).\unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill$\square$

\end{document}